\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,fancyhdr,microtype}
\usepackage[margin=24mm,top=25mm,bottom=24mm,headheight=14pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{HTML}{122F47}
\definecolor{teal}{HTML}{006D66}
\definecolor{slate}{HTML}{40596B}
\definecolor{rulegray}{HTML}{B0C4CB}
\usepackage[colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal,
  pdftitle={New lower bounds for the no-three-in-line problem on the 10 x 10 x 10 and 11 x 11 x 11 grids},
  pdfauthor={Andrius Jurginaitis},pdfsubject={Combinatorial geometry. OEIS A399138. Local stability. Version 1.2.0.},
  pdfkeywords={no-three-in-line, integer grid, Lean 4, explicit constructions, local stability}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\hd}[2]{\par\addvspace{10pt}{\sffamily\bfseries\color{navy}\Large
  \textcolor{teal}{#1}\hspace{.65em}#2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\textcolor{navy}{#1}}}
\newcommand{\subt}[1]{\par\addvspace{7pt}{\sffamily\bfseries\color{teal}\large #1\par}\nobreak}
\newcommand{\smallcap}[1]{{\sffamily\bfseries\footnotesize\color{teal}#1}}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\R}{\mathbb R}
\newcommand{\captiontext}[1]{{\small\color{slate}#1\par}}
\newcommand{\refentry}[2]{\par\noindent\hangindent=19pt\hangafter=1\makebox[19pt][l]{\textcolor{teal}{[#1]}}#2\par}
\newcommand{\sectionpage}[3]{\newpage\pdfbookmark[1]{#2}{#3}\hd{#1}{#2}}
\newcommand{\mathrow}[1]{\renewcommand{\arraystretch}{#1}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\LL}{\mathcal L}
\newcommand{\MM}{\mathcal M}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{1. The two lower bounds}{bounds}
\smallcap{COMBINATORIAL GEOMETRY\qquad / \qquad RESEARCH NOTE}
\par\vspace{3pt}
{\raggedright\sffamily\bfseries\color{navy}\fontsize{22.5}{26}\selectfont
New lower bounds for the no-three-in-line\\
problem on the \(10^3\) and \(11^3\) grids\par}
\vspace{4pt}
{\large\bfseries Andrius Jurginaitis}\hfill{\sffamily\small 2 January 2027}\par
{\small\itshape Independent researcher, Lithuania}\par
\vspace{3pt}{\color{teal}\hrule height 1pt}\vspace{6pt}

\lead{Abstract.}
We construct two noncongruent sets of 139 points in the \(10^3\) integer grid and one of 166 points in the \(11^3\) grid. No real line contains three points of any one set. These sizes improve the lower bounds of Kudriashov by one and two points, respectively. We also prove local stability. In the \(10^3\) grid, any larger admissible set must omit at least 16 points of each construction. In the \(11^3\) grid, it must omit at least 18. We give all coordinates and Lean~4 proofs of both results.

\hd{1}{The two lower bounds}
For \(n\geq1\), write \(G_n=\{0,\ldots,n-1\}^3\). Call a subset of \(G_n\) \emph{admissible} if no three distinct members lie on a line in \(\R^3\). Let \(a(n)\) be the largest size of such a subset [1]. Collinear points need not be equally spaced. Kudriashov [2,3] gave constructions with 138 points for \(n=10\) and 164 points for \(n=11\).

\lead{Theorem 1.} \emph{The sets \(A,B\subset G_{10}\) and \(C\subset G_{11}\) in Appendix~A establish}
\[
  \boxed{\quad a(10)\geq139\qquad\text{and}\qquad a(11)\geq166.\quad}
\]
\lead{Proof.}
For three distinct points \(p,q,r\) write \(u=q-p\), \(v=r-p\) and set
\[
  D(p,q,r)=(u\cdot u)(v\cdot v)-(u\cdot v)^2
    =\sum_{1\leq i<j\leq 3}(u_i v_j-u_j v_i)^2.
\]
The three points lie on one line exactly when \(D=0\). Reading the entries in Appendix~A gives the following integer counts. Each set has the indicated number of distinct points in its grid.

\begin{center}
\renewcommand{\arraystretch}{1.11}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Set & Side \(n\) & Points & Triples tested & \(\min D\) & Triples with \(D=0\)\\
\midrule
\(A\) & 10 & 139 & 437,989 & 1 & 0\\
\(B\) & 10 & 139 & 437,989 & 1 & 0\\
\(C\) & 11 & 166 & 748,660 & 1 & 0\\
\bottomrule
\end{tabular*}
\end{center}
For a list of \(k\) points, the integer computation runs over all indices \(i<j<\ell\). Thus it checks each of the \(\binom{k}{3}\) unordered triples once. The positive minima exclude collinearity in all three sets. \hfill\(\square\)

\subt{Scope of the result}
Theorem~1 uses only the coordinates and the integer test. Sections~2--4 describe the search. Section~5 analyses single insertions and Section~6 treats simultaneous exchanges without symmetry restrictions. Section~7 describes the two formal proofs. The exact maxima remain open.

\sectionpage{2}{Symmetric point sets}{symmetry}
The 48 symmetries of \(G_n\) permute the coordinates and independently replace each coordinate \(u\) by \(n-1-u\). Choose a subgroup \(H\). The orbit \(Hp=\{hp:h\in H\}\) collects all points forced by selecting \(p\) in an \(H\)-invariant set. A union of orbits is automatically invariant, so one binary variable per orbit is enough.

\subt{One mirror for the two sets of size 139}
For \(A\) and \(B\), impose the reflection \((x,y,z)\mapsto(x,z,y)\). It fixes the 100 sites on \(y=z\) and pairs the remaining 900 sites. In particular, a set of odd size must use an odd number of fixed sites. Both sets use 11 fixed sites and 64 pairs. The first two panels of Figure~1 show that the same reflection permits quite different sections.

\subt{Two mirrors for the set of size 166}
For \(C\), let \(H\) be generated by the two commuting reflections
\[
  (x,y,z)\mapsto(y,x,z),\qquad (x,y,z)\mapsto(10-y,10-x,z).
\]
Their product is a half-turn about \(x=y=5\). In each horizontal slice the centre is fixed. The other 20 sites on the diagonals form 10 pairs, and the 100 off-diagonal sites form 25 quartets. The 11 centres lie on a single line, so at most two can be selected. The construction uses none of them.

\begin{center}
\includegraphics[width=.98\linewidth]{layers.pdf}
\end{center}
\vspace{-5pt}
\captiontext{\lead{Figure 1.} One section of each set. Dashed diagonals mark the imposed reflections. The first two panels show \(x=0\) in the \(yz\)-plane. The last shows \(z=0\) in the \(xy\)-plane.}

\begin{center}
\mathrow{1.13}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Sets & \(|H|\) & Available orbits & Selected orbits & Points\\
\midrule
\(A,B\) (each) & 2 & \(100+450=550\) & \(11+64=75\) & \(11+2\cdot64=139\)\\
\(C\) & 4 & \(11+110+275=396\) & \(0+13+35=48\) & \(2\cdot13+4\cdot35=166\)\\
\bottomrule
\end{tabular*}
\end{center}
The summands in the two orbit columns are ordered by orbit size \(1,2,4\), omitting size 4 for the reflection group. Choosing an orbit fixes several sites at once and reduces the number of variables. It also excludes all solutions lacking the chosen symmetry. We use this restriction only for discovery. The checks of Section~1 test every triple of selected points.

\sectionpage{3}{Counting the line constraints}{lines}
Let \(\LL_n\) consist of all intersections of a real line with \(G_n\) containing at least three sites. We keep the entire intersection. For the point orbits \(O_1,\dots,O_r\) of Section~2 and \(L\in\LL_n\), form the row
\[
 m(L)_i=|L\cap O_i|,\qquad
 \MM=\{m(L):L\in\LL_n\}.
\]
If \(s_i\) records whether we select \(O_i\), the line contains \(m(L)\cdot s\) selected points. Admissibility is equivalent to \(m\cdot s\leq2\) for each distinct \(m\in\MM\). This removes repeated constraints while retaining multiplicities within an orbit.

\subt{Counting before symmetry reduction}
In dimension \(d\), use integer steps \(v\) whose coordinates have greatest common divisor one. Take the first nonzero coordinate positive and require \(2\|v\|_\infty\leq n-1\). Every line with at least three grid sites has a unique such direction. Write \(x_+=\max(x,0)\). For \(j=2,3\) the number of segments spanning \(j\) steps is
\[
 T_j(n,d)=\sum_v\prod_{i=1}^{d}(n-j|v_i|)_+ .
\]
Indeed, each factor counts the possible starting coordinates. A line with \(h\) sites contributes \((h-2)_+-(h-3)_+\) to \(T_2-T_3\), which is one exactly when \(h\geq3\). Thus \(L_d(n)=T_2(n,d)-T_3(n,d)\) counts the required lines.
\begin{center}
\mathrow{1.10}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}crrr|rrr@{}}
\toprule
 & \multicolumn{3}{c|}{Plane \((d=2)\)} & \multicolumn{3}{c}{Cube \((d=3)\)}\\
\(n\)& \(T_2\)& \(T_3\)& \(L_2\)& \(T_2\)& \(T_3\)& \(L_3\)\\
\midrule
10 & 800 & 394 & 406 & 51,296 & 16,372 & 34,924\\
11 & 1,196 & 568 & 628 & 94,197 & 28,808 & 65,389\\
\bottomrule
\end{tabular*}
\end{center}

\subt{An independent count of line orbits}
A line fixed setwise by a reflection must lie in the mirror or be perpendicular to it. Indeed its direction is an eigenvector, and a parallel line off the mirror moves to a distinct line. The mirror contributes \(L_2(n)\) lines. In each of \(n\) slices, the perpendicular diagonals have lengths \(1,2,\ldots,n,\ldots,2,1\), giving \(2n-5\) of length at least three. The two reflection counts are therefore 556 at \(n=10\) and 815 per mirror at \(n=11\).

The half-turn fixes the central vertical axis and the horizontal lines through the slice centres. Counting primitive planar directions up to sign with maximum norm \(1,2,3,4,5\) gives \(4,4,8,8,16\), respectively. This gives \(1+11\cdot40=441\) fixed lines. Averaging the fixed-line counts over each group by Burnside's lemma gives
\[
 \frac{34\,924+556}{2}=17\,740,\qquad
 \frac{65\,389+2\cdot815+441}{4}=16\,865.
\]
For \(g\in H\), the equality \(gO_i=O_i\) gives \(m(gL)=m(L)\). Every line orbit therefore gives one row. Direct enumeration gives precisely these two numbers of distinct rows. Consequently, in these examples no two different line orbits give the same row.

\sectionpage{4}{Tabu search on point orbits}{search}
Let \(w_i=|O_i|\) and \(N(s)=\sum_i w_i s_i\). For a target \(K\), we seek \(N(s)\geq K\) and \(F(s)=0\), where the penalty is
\[
 F(s)=\sum_{m\in\MM}\binom{m\cdot s}{3},
 \qquad \binom{j}{3}=0\quad\text{for }0\leq j<3.
\]
Every term is nonnegative, so \(F(s)=0\) is precisely the admissibility criterion of Section~3. A row stands for an entire line orbit. Its weight is one in these runs, so a positive value of \(F\) need not equal the number of collinear triples in the cube.

\subt{One search trajectory}
We use the short-term memory principle of tabu search [4]. Let \(s^{(i)}\) be the state after toggling orbit \(O_i\). For an addition the cost per point is
\((F(s^{(i)})-F(s))/w_i\). For a removal we maximise \((F(s)-F(s^{(i)}))/w_i\). Dividing by orbit size makes moves of different sizes comparable.

\lead{1. Initialise.} Start from the empty set. Add an orbit of least cost per point until \(N(s)\geq K\), recomputing the choice after each addition. Break ties using the seeded pseudorandom generator.

\lead{2. Test and perturb.} At the start of an iteration, accept a state of size at least \(K\) if \(F(s)=0\). Otherwise remove an eligible selected orbit of greatest gain per point. If none is eligible, advance the iteration counter.

\lead{3. Refill and trim.} Refill using eligible additions of least cost per point. If the total exceeds \(K\), the program can discard surplus orbits with positive absolute gain while keeping at least \(K\) points. This last pass ignores tabu status. The code bounds both loops and returns to the test in step~2.

A recently moved orbit can be temporarily ineligible for reversal. After an ordinary toggle at iteration \(t\), the orbit next becomes eligible at \(t+T+u\), where \(u\) is a pseudorandom integer in \(\{0,\ldots,5\}\). The base \(T\) depends on the move. Only rows incident with the toggled orbit change occupancy, so the solver updates scores through these rows.

\subt{Parameters of the successful runs}
\begin{center}
\mathrow{1.13}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
Set & Class & Seed & \(K\) & \(T_{\rm remove}\) & \(T_{\rm add}\) & Limit (s) & Returned\\
\midrule
\(A\) & 4 & 1001 & 139 & 0 & 0 & 600 & 139\\
\(B\) & 4 & 1003 & 139 & 0 & 0 & 3,000 & 139\\
\(C\) & 11 & 1102 & 165 & 0 & 1 & 600 & 166\\
\bottomrule
\end{tabular*}
\end{center}
Class numbers refer to the supplied C++ program. Each run used one thread and an iteration limit of \(5\cdot10^7\) per restart. The time column gives a budget, in seconds, for the whole run. A final whole orbit can take the size past the target, as in \(C\). At zero penalty no deletion gives positive gain. The solver checks the resulting triples by cross products before saving the set. These three successful runs alone do not estimate a success rate.

\sectionpage{5}{Geometry of the three configurations}{geometry}
An isometry preserves the number of unordered pairs at distance one. Testing \(p+e_i\) for every selected \(p\) and each positive coordinate unit vector \(e_i\) gives 20 such pairs in \(A\) and 36 in \(B\). Thus the two sets are noncongruent even under arbitrary Euclidean isometries. Among the 48 cube symmetries \(g\), the largest value of \(|A\cap gB|\) is 33.

\subt{How many deletions does one insertion require?}
For an admissible set \(S\) and an empty site \(q\), let \(b_S(q)\) be the number of lines through \(q\) containing two points of \(S\). We count all geometric lines here, before any symmetry reduction.

\lead{Lemma 1.} \emph{The fewest points that must be deleted from \(S\) to make the single insertion of \(q\) admissible is \(b_S(q)\).}

\lead{Proof.} Each such line contributes a pair of selected points. Distinct lines through \(q\) meet only at \(q\), so the pairs are disjoint. At least one point of every pair must be removed. Deleting one endpoint of each pair suffices because every new forbidden triple would have to contain \(q\). \hfill\(\square\)

\begin{center}
\includegraphics[width=.99\linewidth]{blocking.pdf}
\end{center}
\vspace{-6pt}
\captiontext{\lead{Figure 2.} The horizontal axis gives \(b_S(q)\). Bar heights give the fraction of all empty sites with that count. Teal marks counts below three. The two sites with just one blocking line occur in \(B\).}

\begin{center}
\mathrow{1.12}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Set & \(\min b\) & \(\max b\) & \(\sum_q b_S(q)\) & \(b=1\) & \(b=2\) & One-for-one swaps\\
\midrule
\(A\) & 2 & 16 & 6,173 & 0 & 3 & 0\\
\(B\) & 1 & 17 & 6,058 & 2 & 5 & 4\\
\(C\) & 2 & 21 & 8,927 & 0 & 2 & 0\\
\bottomrule
\end{tabular*}
\end{center}
The columns \(b=1\) and \(b=2\) give the number of empty sites with the stated count. The sum includes every site outside \(S\). We obtained the table in two ways, by enumerating the grid lines and by extending the lines through pairs in \(S\) (Section~8).

\lead{Consequence.} All three sets are maximal under inclusion. Removing one point from \(A\) or \(C\) frees no previously empty site. For \(B\) the only sites with \(b=1\) and their blocking pairs are
\[
 (1,1,7)\ \longleftrightarrow\ \{(7,1,4),(9,1,3)\},
 \qquad (1,7,1)\ \longleftrightarrow\ \{(7,4,1),(9,3,1)\}.
\]
The two pairs are disjoint. Each endpoint allows one swap and no deletion frees both sites. Hence no admissible set larger than \(S\) can be obtained while retaining all but at most one point of \(S\). This conclusion imposes no symmetry on the new set.

\sectionpage{6}{Local stability under simultaneous exchanges}{stability}
Fix a set \(S\) from Appendix~A. For any admissible \(T\) in the same grid, put \(d=|S\setminus T|\) and \(a=|T\setminus S|\). These count the original points omitted and the new points inserted. A strict improvement means \(a>d\). The comparison set \(T\) need not have any symmetry.

\lead{Theorem 2.} \emph{Let \(D_A=D_B=15\) and \(D_C=17\). If \(d\leq D_S\), then \(|T|\leq |S|\). In particular, every strict improvement satisfies all three inequalities in the corresponding row.}

\begin{center}
\mathrow{1.20}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Set \(S\) & Size & Deletions \(d\) & Insertions \(a\) & Overlap \(|S\cap T|\)\\
\midrule
\(A\) & 139 & \(\geq 16\) & \(\geq 17\) & \(\leq 123\)\\
\(B\) & 139 & \(\geq 16\) & \(\geq 17\) & \(\leq 123\)\\
\(C\) & 166 & \(\geq 18\) & \(\geq 19\) & \(\leq 148\)\\
\bottomrule
\end{tabular*}
\end{center}

\lead{Proof.} Suppose \(T\) is larger. Retain the common points and any \(d+1\) of the new ones. The resulting subset is still admissible. Thus for each budget \(k\) from zero to the stated limit it suffices to rule out \(k+1\) insertions at a cost of at most \(k\) deletions.

\subt{Which deletions are forced?}
For a proposed insertion set \(Q\subseteq G_n\setminus S\), form a graph on \(S\). Add an edge for each pair collinear with a site of \(Q\). If two sites of \(Q\) are collinear with \(p\in S\), add a loop at \(p\). A deletion set must meet every edge, including each loop. Conversely, if \(Q\) itself is admissible, any such vertex cover suffices. Indeed, a forbidden triple in the resulting set would contain one or two new points and so would give an uncovered edge or loop.

\subt{Exhausting the possible insertions}
The checker branches on taking or skipping each candidate site. For one site the blocking pairs are disjoint by Lemma~1. If \(b\) pairs remain for a chosen site, at least \(b\) deletions must lie among their endpoints. We reduce the budget by \(b\) and drop all later pairs touching any of these endpoints. This relaxation keeps every feasible choice and avoids counting a deletion twice.

A branch closes if too few candidate sites remain. Stronger tests use the original pairs of the chosen sites, check for collinear insertions and test for a vertex cover within the original budget. For an uncovered edge the cover must take one of its endpoints. A loop forces its sole endpoint. Every geometric constraint used for pruning is checked in Lean.

A symmetry preserving \(S\) carries any improvement to another one with the same counts. We may therefore discard a first choice if a symmetry maps it to an earlier site and all earlier first choices have been excluded.

\lead{Coverage.} Lean checks budgets 0--12 for \(A,B\) and 0--13 for \(C\) directly. For the remaining budgets it splits the ordered lists of possible first choices into adjacent intervals. For each of \(A,B\), the three budgets 13--15 use \(54+72+72=198\) intervals. For \(C\), budgets 14--17 use \(73+49+73+73=268\). Lean checks and joins all \(2\cdot198+268=664\) intervals. Together these computations exclude a gain in all \(16+16+18=50\) cases. The table follows from \(a\geq d+1\) and \(|S\cap T|=|S|-d\). \hfill\(\square\)

\lead{Scope.} An admissible set of 140 points in \(G_{10}\) could share at most 123 with \(A\) and at most 123 with \(B\). Whether any of these necessary bounds can be attained remains open here.

\sectionpage{7}{Formal verification in Lean 4}{formal}
The two proofs use Lean~4.19.0 [5]. Both proofs use the same coordinate lists. The supplement records the axioms of each proof separately.

\subt{Theorem 1 \quad Real lines and kernel computation}
In \code{lean/Grid75.lean}, the theorem \code{Grid75.both\_bounds} states
\[
 \texttt{LowerBound 10 139}\ \land\ \texttt{LowerBound 11 166}.
\]
Each bound asserts the existence of a finite set of the stated size in the grid, with no three distinct members on a common real line. The proof uses Mathlib [6]. If \(p,q,r\) lie on a line \(o+td\), both \(q-p\) and \(r-p\) are multiples of \(d\). Hence every two-coordinate minor vanishes. The lemma \code{collinear\_flat} transfers these equalities to integers by injectivity of \(\ZZ\to\R\). For \(i<j\) the resulting test uses only natural number arithmetic,
\[
 p_i q_j+q_i r_j+r_i p_j=p_j q_i+q_j r_i+r_j p_i .
\]
The lemma \code{bad\_iff} justifies the Boolean tests. The theorem \code{scan\_sound} uses induction on the list and invariance under permutations to cover all triples of distinct members.

For a list of length \(m\), restricting the first index to \([s,t)\) covers \(\binom{m-s}{3}-\binom{m-t}{3}\) triples. The other indices can extend beyond \(t\). A budget of 23,500 triples per block gives 22 blocks each for \(A,B\) and 41 for \(C\). Lean checks each by \code{decide +kernel} and combines them with \code{joinAt}. It also checks length, absence of duplicates and coordinate bounds. The proof for \(A\) and the one for \(B\) each yield the first lower bound. The conjunction uses \(A\) and \(C\). The scans use only \code{propext}. The real statements also use \code{Classical.choice} and \code{Quot.sound}.

\subt{Theorem 2 \quad Integer geometry and native computation}
In \code{exchange/formal/Results.lean}, the theorem \code{Grid75.Exchange.three\_stability\_bounds} proves the conjunction
\[
 \texttt{Stable 10 A 139 15}\ \land\
 \texttt{Stable 10 B 139 15}\ \land\
 \texttt{Stable 11 C 166 17}.
\]
The arguments give the side length, the starting set, its size and the deletion limit. The predicate \code{Stable} includes admissibility, cardinality, the exclusion of a gain and the three inequalities of Theorem~2. It observes a selection at indices \(n^2x+ny+z<n^3\).

This development uses integer minors. The lemma \code{triple\_iff\_affine} proves equivalence to a rational affine relation by clearing denominators. For distinct lattice points, a real scalar relating the displacement vectors is rational, as one sees by dividing in a nonzero component of the first vector. The formal statement for Theorem~2 uses the integer predicate. The component argument above identifies it with real collinearity.

The kernel checks the branching and pruning rules. It also checks the lists of 861, 861 and 1,165 exterior sites and validates the blocking pairs used in the proof. The concrete searches and the admissibility checks in this second proof use \code{native\_decide}. The axiom report therefore includes \code{Lean.ofReduceBool}, requiring trust in the Lean compiler and runtime, the C compiler and the machine executing the checks. The proof uses no external SAT solver or search transcript as a premise.

\sectionpage{8}{Reproduction and contributions}{reproduce}
\subt{From a search record to a certificate}
Each line in \code{search/records/} contains a seed and the point numbers \(n^2x+ny+z\). For example, at \(n=10\) the number 46 decodes to \((0,4,6)\), one of the two entries of cell \(06\) in the first table of Appendix~A. The script \code{check.py} matches these numbers to the plain text triples in \code{witnesses/}, verifies the SHA-256 manifest and regenerates the Lean literals and appendix source in memory.

\lead{Independent integer checks.} The first verifier, \code{verify.py}, tests cross products and canonical lines through pairs. The 9,591 pairs in each of \(A,B\) and 13,695 in \(C\) determine as many distinct lines as there are pairs. A second program, \code{audit.py}, evaluates the Gram determinants of all 1,624,638 triples and enumerates maximal grid lines by primitive steps. Neither verifier requires the search executable.

\lead{Supplementary computations.} The program \code{line\_counts.py} uses segment sums and fixed lines. The program \code{experiments.py} instead visits every line, forms its orbit row and increments the count at each empty site on a line with two selected points. A second computation, \code{paper/distribution.py}, walks the lines determined by selected pairs and reproduces all three histograms of Figure~2.

\subt{Minimal verification procedure}
Run \code{python3 -B check.py} from the supplement root with Python 3.10 or later. This checks both copies of the coordinates, regenerates the geometric tables and audits the recorded interval results. With Poppler, \code{python3 -B paper/check\_pdf.py} checks the printed bounds and decodes every coordinate in Appendix~A.

\lead{Formal replay.} For Theorem~1, install the pinned dependencies as described in \code{lean/README.md} and run \code{lake env bash check.sh} in \code{lean/}. For Theorem~2, run \code{python3 -B exchange/verify.py --full --workers 6} from a fresh extraction at the supplement root. This rebuilds the proof from source. The guide in \code{exchange/README.md} gives shorter checks and instructions for resuming a partial run.

\subt{Contributions and use of AI}
Andrius Jurginaitis directed the investigation. Anthropic Claude agents implemented and ran the search, produced the point lists, prepared the initial verifier and reported the local bounds. OpenAI Codex independently checked the results, developed and ran the formal proofs, and prepared the manuscript, figures and supplement. The author is responsible for the content. The supplement includes a detailed account in \code{AI-USE.md}.

\subt{References}
{\small\setlength{\parskip}{3pt}
\refentry{1}{OEIS Foundation Inc. \emph{The On-Line Encyclopedia of Integer Sequences}, \href{https://oeis.org/A399138}{A399138}. Accessed 2 January 2027.}
\refentry{2}{A.\ Kudriashov. \emph{Certified computations on no-three-in-line problems: exact values and witnesses in the cube, and the Guy--Kelly count in the plane}. \href{https://arxiv.org/abs/2609.25133v1}{arXiv:2609.25133v1} (2026).}
\refentry{3}{A.\ Kudriashov. \emph{a399138-witnesses}, v1.0. Zenodo (2026). \href{https://doi.org/10.5281/zenodo.22271376}{doi:10.5281/zenodo.22271376}.}
\refentry{4}{F.\ Glover. Tabu Search---Part I. \emph{ORSA J. Comput.} 1 (1989), 190--206. \href{https://doi.org/10.1287/ijoc.1.3.190}{doi:10.1287/ijoc.1.3.190}.}
\refentry{5}{L.\ de Moura and S.\ Ullrich. The Lean 4 theorem prover and programming language. \emph{CADE-28} (2021). \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.}
\refentry{6}{The mathlib Community. The Lean mathematical library. \emph{CPP} (2020). \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.}
}
\sectionpage{A}{Coordinates of the three sets}{coordinates}
For each row \(x\) and column \(y\), read each symbol in the cell as one value of \(z\). A dot means no point. The symbol \texttt{A} denotes 10. Thus \texttt{06} in row 0, column 4 of set \(A\) gives \((0,4,0)\) and \((0,4,6)\). The last column counts the points with first coordinate \(x\).
\newcommand{\nilcell}{\textcolor{slate}{\(\cdot\)}}
\newcommand{\rowindex}[1]{\textcolor{teal}{\textbf{#1}}}
\newcommand{\gridstart}[3]{\par\addvspace{10pt}{\sffamily\bfseries\fontsize{11}{12}\selectfont\color{navy}Set #1\quad\textcolor{teal}{#3 points}\hfill\(\boldsymbol{#2\times#2\times#2}\)\par}\nobreak}
\begingroup\ttfamily\fontsize{9.5}{10.7}\selectfont\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.02}
\setlength{\parskip}{3pt}
\gridstart{A}{10}{139}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rccccccccccr@{}}
\toprule
$x\,{\backslash}\,y$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & $|S_x|$ \\
\midrule
\rowindex{0} & 4 & 57 & 7 & 8 & 06 & 18 & 46 & 12 & 35 & \nilcell & 15 \\
\rowindex{1} & 3 & 47 & 9 & 04 & 13 & 7 & 8 & 15 & 6 & 29 & 15 \\
\rowindex{2} & 06 & 28 & 16 & 8 & 9 & 59 & 02 & \nilcell & 13 & 45 & 16 \\
\rowindex{3} & 35 & 35 & 9 & 01 & \nilcell & 01 & 8 & 8 & 67 & 2 & 14 \\
\rowindex{4} & 17 & 03 & \nilcell & 16 & \nilcell & \nilcell & 39 & 0 & 8 & 6 & 11 \\
\rowindex{5} & 25 & 89 & 0 & \nilcell & 49 & 0 & \nilcell & 8 & 17 & 14 & 13 \\
\rowindex{6} & 17 & 0 & 78 & 9 & \nilcell & \nilcell & 9 & 02 & 28 & 36 & 13 \\
\rowindex{7} & 8 & 46 & 2 & \nilcell & 18 & \nilcell & 17 & 69 & 04 & 7 & 13 \\
\rowindex{8} & 2 & \nilcell & 04 & 67 & 2 & 8 & 3 & 37 & 5 & 9 & 12 \\
\rowindex{9} & \nilcell & 26 & 18 & 35 & 8 & 39 & 17 & 69 & 24 & 57 & 17 \\
\bottomrule
\end{tabular*}
\par
\gridstart{B}{10}{139}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rccccccccccr@{}}
\toprule
$x\,{\backslash}\,y$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & $|S_x|$ \\
\midrule
\rowindex{0} & 9 & 5 & 35 & 29 & 67 & 12 & 48 & 48 & 67 & 03 & 18 \\
\rowindex{1} & 5 & 2 & 18 & 34 & 34 & 08 & \nilcell & 9 & 25 & 7 & 14 \\
\rowindex{2} & 67 & 18 & 6 & \nilcell & \nilcell & 79 & 02 & 05 & 1 & 59 & 14 \\
\rowindex{3} & 02 & 5 & 0 & \nilcell & 68 & 1 & 4 & \nilcell & 49 & 89 & 12 \\
\rowindex{4} & 27 & 8 & 0 & \nilcell & 89 & \nilcell & 9 & 0 & 14 & 46 & 12 \\
\rowindex{5} & 68 & 69 & 79 & \nilcell & \nilcell & \nilcell & 01 & 2 & 08 & 12 & 13 \\
\rowindex{6} & 14 & 0 & \nilcell & \nilcell & 0 & 5 & 8 & \nilcell & 68 & \nilcell & 8 \\
\rowindex{7} & 13 & 04 & 69 & 07 & 1 & 7 & 2 & 35 & 9 & 28 & 16 \\
\rowindex{8} & 4 & 17 & 3 & 28 & 0 & 58 & 9 & 19 & 35 & 67 & 16 \\
\rowindex{9} & 39 & 34 & 48 & 01 & 12 & 6 & 57 & 6 & 2 & 0 & 16 \\
\bottomrule
\end{tabular*}
\par
\gridstart{C}{11}{166}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rcccccccccccr@{}}
\toprule
$x\,{\backslash}\,y$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & $|S_x|$ \\
\midrule
\rowindex{0} & \nilcell & \nilcell & 16 & 35 & 8 & 26 & 78 & 04 & 24 & 57 & 39 & 17 \\
\rowindex{1} & \nilcell & 58 & 89 & 23 & 01 & 34 & 9A & 01 & 2A & 7 & 57 & 19 \\
\rowindex{2} & 16 & 89 & 01 & A & \nilcell & 8 & 5 & \nilcell & 46 & 2A & 24 & 15 \\
\rowindex{3} & 35 & 23 & A & 9A & 1 & \nilcell & 9 & 2 & \nilcell & 01 & 04 & 14 \\
\rowindex{4} & 8 & 01 & \nilcell & 1 & \nilcell & 0 & A & 9 & 5 & 9A & 78 & 12 \\
\rowindex{5} & 26 & 34 & 8 & \nilcell & 0 & \nilcell & 0 & \nilcell & 8 & 34 & 26 & 12 \\
\rowindex{6} & 78 & 9A & 5 & 9 & A & 0 & \nilcell & 1 & \nilcell & 01 & 8 & 12 \\
\rowindex{7} & 04 & 01 & \nilcell & 2 & 9 & \nilcell & 1 & 9A & A & 23 & 35 & 14 \\
\rowindex{8} & 24 & 2A & 46 & \nilcell & 5 & 8 & \nilcell & A & 01 & 89 & 16 & 15 \\
\rowindex{9} & 57 & 7 & 2A & 01 & 9A & 34 & 01 & 23 & 89 & 58 & \nilcell & 19 \\
\rowindex{10} & 39 & 57 & 24 & 04 & 78 & 26 & 8 & 35 & 16 & \nilcell & \nilcell & 17 \\
\bottomrule
\end{tabular*}
\par

\endgroup
\end{document}